\documentclass[11pt]{article}
\usepackage[letterpaper,margin=.96in,top=.84in,bottom=.87in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{tikz}
\usepackage{hyperref}
\hypersetup{pdftitle={Anonymous Vote Replication: Exact Minimax Accuracy, Dependence and Poisson Limits},pdfauthor={Viktor Diakin},hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\B}{\mathrm B}
\newcommand{\I}{\mathrm I}
\newcommand{\G}{\mathcal G}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\Bin}{\operatorname{Bin}}
\definecolor{ink}{HTML}{153553}
\definecolor{teal}{HTML}{007568}
\definecolor{rust}{HTML}{AF482A}
\begin{document}
\begin{center}
{\LARGE\bfseries Anonymous Vote Replication\par}
\vspace{4pt}
{\Large Exact Minimax Accuracy, Dependence and Poisson Limits\par}
\vspace{11pt}
{\large Viktor Diakin\par}
Viramelis Research Laboratory\\[3pt]
{\small Manuscript 2.0 \quad$\cdot$\quad 12 December 2026}
\end{center}
\begin{abstract}
Each of \(k\) binary votes appears between one and \(b\) times. An observer sees only the two displayed counts. How much does aggregation guarantee when the original votes can also be dependent? For arbitrary known conditional laws we compute the exact minimax accuracy in linear time after aggregating the appropriate masses by count. For exchangeable errors with known marginal accuracy and an upper bound on pairwise correlation, we give a closed finite formula, a single optimal randomized test and a least favourable law. We identify the strict threshold for outperforming one original voter, even if correlation is specified exactly. At \(p=5/6\) and \(b=2\), the worst accuracy under pairwise independence is \(19/24\), \(5/6\) and \(31/36\) for six, nine and twelve voters. With growing replication caps, pairwise independence permits accuracy tending to chance even as each voter becomes nearly perfect. We compare this limit with the residual-dependent Poisson limits under joint independence.
\end{abstract}

\section{The same pairs, opposite decisions}\label{sec:intro}
Consider six voters whose individual accuracy is \(5/6\). A replicator sees the votes, but does not know the truth, and can display each vote once or twice. With independent errors the best guaranteed accuracy is \(125/144\), above \(5/6\). Now draw the number \(E\) of errors as follows and choose the erroneous voters uniformly given \(E\).
\[
   \PP(E=0)=\tfrac5{12},\qquad \PP(E=1)=\tfrac16,\qquad
   \PP(E=2)=\tfrac5{12}.
\]
As \(\E E=1\) and \(\E[E(E-1)]=5/6\), a specified voter errs with probability \(1/6\), and two specified voters both err with probability \(1/36\). Every pair has exactly its independent law. Yet when \(E=2\), doubling both minority votes produces \((4,4)\) under either truth. For \(E\le1\) the displayed majority is necessarily correct. Thus majority with fair ties and this copying rule certify the value
\[
             \tfrac7{12}+\tfrac12\cdot\tfrac5{12}=\tfrac{19}{24}<\tfrac56 .
\]
The reversal concerns the \emph{optimal} observer. It persists if the replicator learns the truth. In that case the independent value is \(26875/31104>5/6\).

This example separates two questions. Given the full law, can the panel beat an original voter? Given only the marginal accuracy and a correlation constraint, is there one observer that beats an original voter for \emph{every} admissible law? We solve the first by matching, and the second by exploiting the exact lattice of possible margins.

\paragraph{A second scale.}
With 100 voters, individual accuracy \(99\%\) and at most 99 appearances per vote, the worst accuracy under pairwise independence is exactly \(50.49\%\) in both games. Under joint independence the value is about \(68.30\%\). Section~\ref{sec:rare} explains how a single error can erase almost all information in this regime. Sections~\ref{sec:robust}--\ref{sec:fixedlimits} give the finite threshold and the transition for fixed \(b\).

\newpage
\section{A known law of dependent votes}\label{sec:known}
The truth \(Y\) is uniform on \(\{0,1\}\). Conditional on \(Y=y\), the ordered vote vector \(v\in\{0,1\}^k\) has law \(P_y\). Let \(x=|v|\) count its ones. For integers \(k,b\ge1\) the feasible displays are
\[
 R_x=\big([x,bx]\times[k-x,b(k-x)]\big)\cap\mathbb Z^2.
\]
Allocate integer multiplicities in \(\{1,\ldots,b\}\) within each type to realize any such display. No votes can be dropped or changed. The observer sees both counts, including their variable total, without identities or order.

A truth-blind replicator (\(\B\)) uses one randomized kernel from \(v\) to \(R_x\). A truth-informed replicator (\(\I\)) may also condition on \(Y\). The observer chooses a randomized test \(q(o)\in[0,1]\), the probability of reporting 1 on display \(o\). Write \(V_G=\max_q\min_K\PP(\text{correct})\) for game \(G\in\{\B,\I\}\), averaging the two truths \emph{before} minimizing. Put \(D_G=2V_G-1\). The observer knows both input laws in this section.

\begin{theorem}[Ordered inputs and a linear scan]\label{th:scan}
Form two arrays of left and right masses indexed by the original one count. With \([t]_+=\max(t,0)\), use
\begin{align*}
 L_x^\B&=\sum_{|v|=x}[P_1(v)-P_0(v)]_+,&
 R_x^\B&=\sum_{|v|=x}[P_0(v)-P_1(v)]_+,\\
 L_x^\I&=\sum_{|v|=x}P_1(v),&
 R_x^\I&=\sum_{|v|=x}P_0(v).
\end{align*}
Write \(W=\sum_x L_x^G=\sum_x R_x^G\). Join left \(x\) to right \(y\) when
\[
 \ell_x=\max\{\ceil{x/b},k-b(k-x)\}\ \le y\le\
 u_x=\min\{bx,k-\ceil{(k-x)/b}\}.
\]
Let \(N(S)\) be the set of right neighbours of a left subset \(S\). Then
\begin{equation}\label{eq:scan}
 D_G=W-M=\max_{S\subseteq\{0,\ldots,k\}}
       \left(\sum_{x\in S}L_x^G-\sum_{y\in N(S)}R_y^G\right),
\end{equation}
where \(M\) is the maximum fractional matching mass. Scan \(x\) in order, sending as much mass as possible to the smallest eligible \(y\) with capacity left until the row is exhausted or blocked. This takes \(O(k)\) arithmetic operations given the arrays.
\end{theorem}
\begin{proof}
The edge condition says exactly that \(R_x\cap R_y\ne\varnothing\). In the blind game a vector's common mass cancels under its single kernel. Residuals of a given sign at the same count can use any common routing, since all have the same feasible outputs. In the informed game one routes the full masses separately. Send matched portions to points of intersection, normalizing each nonzero row or column by its mass to get a kernel. Unmatched portions may go anywhere feasible. The output total variation is at most \(W-M\). Under equal priors this bounds the accuracy of even the best test by \((1+W-M)/2\).

Max-flow min-cut gives the deficit in \eqref{eq:scan}. Report 1 on the union of the rectangles for a maximizing \(S\), and 0 elsewhere. Every left input in \(S\) must enter and only right neighbours can enter, giving the reverse bound. The empty set is allowed.

Both interval endpoints are nondecreasing. Discard right mass below \(\ell_x\) permanently. At the first feasible pair \((x,y)\), a maximum matching can saturate the smaller remaining capacity. If \(x\) uses \(y'>y\) and \(y\) serves \(x'>x\), then \(\ell_{x'}\le y\le y'\le u_x\le u_{x'}\). Exchange the smaller flow onto \((x,y),(x',y')\). With one free endpoint redirect existing flow. Two free endpoints contradict optimality. Iterate on residual capacities. Each step advances a row or column. Preparing the arrays from vector laws may take exponential time.
\end{proof}

\newpage
\paragraph{Why the order of subtraction matters.}
For \(k=4,b=2\), let \(P_1\) give equal mass to \(0111,0011\), and \(P_0\) equal mass to \(1000,1100\). The blind value is \(1/2\), since the count-three vector can match the opposite tie and conversely. Replace \(1100\) by \(0011\) under \(P_0\). Both count laws stay unchanged, but now the tie cancels before matching and \(V_\B=3/4\). If the replicator sees only \(x\), one must take the positive part \emph{after} summing over \(v\).

\paragraph{Exchangeable special case.}
For the remainder, unless specified otherwise, draw \(E\) with probabilities \(w_e\), the same under either truth. Conditional on \(E=e\), choose the \(e\) errors uniformly among all subsets. Now \(P_1(X=x)=w_{k-x}\) and \(P_0(X=x)=w_x\), where \(X\) counts original ones. Within a count the conditional vector is uniform, so subtraction commutes with aggregation. The individual accuracy is \(p=1-\E E/k\), assumed at least \(1/2\), and we set \(m=2p-1\). For any known law the precise gain criterion is \(W-M>m\). Equality gives the accuracy of a single original voter. Complete loss of information occurs exactly at \(M=W\).

\paragraph{Prefix formula and the four-voter example.}
If \(a_e=w_e-w_{k-e}\ge0\) for \(0\le e\le L=\floor{(k-1)/2}\), write \(A(t)=\sum_{0\le e\le\min(t,L)}a_e\) and \(h(e)=\max\{\ceil{(k-e)/b},k-be\}\). Then
\begin{equation}\label{eq:prefix}
 D_\B=\max\left(0,\max_{0\le e\le L}\{A(e)+A(h(e)-1)-A(L)\}\right).
\end{equation}
Indeed, positive count \(k-e\) can meet negative count \(f\le L\) exactly for \(f\ge h(e)\). These suffixes expand with \(e\), so filling a nonempty left set up to its largest error index costs no new neighbours. This recovers the independent formula of \cite{original} for \(E\sim\Bin(k,1-p)\) and applies more broadly. If signs reverse, use \eqref{eq:scan}.

For \(k=4,b=2,p=2/3\) the independent weights in units of \(1/81\) are \(16,32,24,8,1\). Blind residuals \(15,24\) have no cross-edge, giving \(V_\B=20/27\). In error coordinates the informed game matches \(0\leftrightarrow4,\ 1\leftrightarrow2,\ 1\leftrightarrow3\) with respective masses \(1,24,8\) in each direction. Zero errors can meet only four, so mass \(15\) must remain unmatched and \(V_\I=16/27\). The gap equals half the tie probability. With \(b=1\) either value is the original Bayes accuracy. For \(p=1\) both equal one.

\paragraph{Checking the six-voter comparison.}
In Section~\ref{sec:intro} the independent weights in units of \(1/46656\) are
\[
 15625,\quad18750,\quad9375,\quad2500,\quad375,\quad30,\quad1 .
\]
In the blind game counts with zero or one error have no residual neighbours, and two errors can meet two. This leaves \(15624+18720=34344\) units unmatched. In the informed game match \(0\leftrightarrow6,\ 1\leftrightarrow5,\ 1\leftrightarrow4\) with \(1,30,375\) units in each direction and match counts 2 and 3 to themselves. The left set \(\{0,1\}\) can meet only \(\{4,5,6\}\), certifying the unmatched \(15625+18750-406=33969\) units. These deficits give the independent values on the first page.

\begin{lemma}[Cost of revealing the truth]\label{th:gap}
For arbitrary \(P_1,P_0\),
\[
 0\le V_\B-V_\I\le \tfrac12\sum_v\min\{P_1(v),P_0(v)\}.
\]
\end{lemma}
\begin{proof}
The informed player may ignore \(Y\). Conversely, the blind player can substitute the Bayes estimate from \(v\) for \(Y\) in any informed rule. Coupled with the same randomization, the displays agree whenever the estimate is right. Its error probability is the stated bound. Minimize for each test, then maximize over tests.
\end{proof}

\newpage
\section{Unknown dependence and a sharp moment bound}\label{sec:robust}
Now the observer knows \(k,b,p\) and a bound on the second moment of the signed correct margin \(T=1-2E/k\). With the margin grid \(\G=\{-1,-1+2/k,\ldots,1\}\), put
\[
  \E T=m,\qquad \E T^2\le S,\qquad
  H(t)=(u+v)t-uv \quad (u\le t\le v,\ u,v\text{ consecutive in }\G).
\]
Thus \(H\) interpolates \(t^2\) on the grid. It is the least second moment at mean \(t\), by convexity, attained by randomizing on the bracketing points. Call this law \(Q_t\), using a point mass at a grid point. Assume \(H(m)\le S\le1\).

Write \(\mathcal V_G^{\le}(m,S)=\max_q\inf_{w,K}\PP(\text{correct})\) for the value with one test chosen before both the exchangeable error law and replication rule. Superscript \(=\) imposes \(\E T^2=S\). Denote twice these values minus one by \(\mathcal D_G^{\le}\) and \(\mathcal D_G^{=}\). For \(k\ge2,\ p<1\), the common conditional Pearson correlation \(\rho\) of two different error indicators satisfies
\begin{equation}\label{eq:moments}
 \E T^2=m^2+(1-m^2)\frac{1+(k-1)\rho}{k}.
\end{equation}
This follows by expanding the variance of the mean of the \(k\) signed correctness indicators. Thus a second-moment cap is exactly a correlation cap. At \(\rho=0\) each pair is independent because the indicators are binary. Feasibility still requires the grid constraint.

\subsection{Which margins can be made indistinguishable?}
Write \(t_e=1-2e/k\). A pair of error counts \((e,f)\) is compatible if \(R_{k-e}\cap R_f\ne\varnothing\), or equivalently
\begin{equation}\label{eq:compat}
 k-e\le bf,\qquad k-f\le be,\qquad f\le b(k-e),\qquad e\le b(k-f).
\end{equation}
Use all such pairs for \(\I\). For \(\B\), omit pairs with exactly one tied count \(k/2\). Indeed, under a common kernel a tied input makes zero contribution to the signed difference for every admissible law. The pair of two ties can be retained. Define \(c_G\) as the smallest \((e+f)/2\) over these pairs and \(r_G=1-2c_G/k\) as their largest average margin.

\begin{lemma}[Discrete boundary]\label{th:centre}
Write \(k=(b+1)n+j,\ 0\le j\le b\). Then
\begin{equation}\label{eq:centre}
 c_\I=n+\tfrac12\min(j,2),\qquad
 c_\B=\begin{cases}2 &(k,b)=(4,2),\\ c_\I &\text{otherwise}.\end{cases}
\end{equation}
For \(0\le t\le r_G\) the law \(Q_t\) can be routed to identical output laws.
\end{lemma}
\begin{proof}
Order \(e\le f\). If \(e\le n\), then \(e+f\ge k-(b-1)e\ge2n+j\). Otherwise \(e+f\ge2n+2\). The pairs \((n,n),(n,n+1),(n+1,n+1)\) attain the respective minima for \(j=0,1,\ge2\), as substitution shows. For \(j=1\) a single tie requires \(2(n+1)=(b+1)n+1\), hence \(n=1,b=2\). There the unique minimizing unordered pair \((1,2)\) is excluded for \(\B\), and \((2,2)\) works.

Every grid margin in \([0,r_G]\) can meet itself at equal displayed counts. For a half-step boundary, \(Q_{r_G}\) puts equal weight on the minimizing pair. Route it to an intersection output and its coordinate swap in the two directions. Positive margins separate the original counts by side of \(k/2\), so this is blind. An informed player can handle a single tie as well. If \(Q_t\) uses the upper point of this pair for \(0<t<r_G\), mix this routing with self-matching at the lower point, splitting any shared input proportionally. Finally, for an odd panel a law straddling zero consists of a symmetric part, which cancels under any common kernel, and possible excess at the positive point, which then lies in \([0,r_G]\).
\end{proof}

\newpage
\subsection{Exact value and an implementable test}
In the next theorem suppress \(G\) and write \(r=r_G\). For successive grid points \(r<u<v\), define \(P_{uv}(t)=(t-u)(t-v)\) and \(B_{uv}=H(r)-(u+v)r+uv>0\).

\begin{theorem}[Correlation cap]\label{th:cap}
The exact guaranteed signed advantage over a fair coin is
\begin{equation}\label{eq:cap}
 \boxed{\displaystyle
 \mathcal D_G^{\le}(m,S)=\max\left\{0,\ \frac{m-r}{1-r},\
 \max_{\substack{u,v\ {\rm consecutive}\\r<u<v}}
 \left(1-\frac{S-(u+v)m+uv}{B_{uv}}\right)\right\}.}
\end{equation}
Omit an empty inner maximum. If \(m\le r\), the value is zero. Otherwise let \(d\) denote the right side. A least favourable margin law is
\begin{equation}\label{eq:law}
             (1-d)Q_r+dQ_{\,r+(m-r)/d}.
\end{equation}
The maximum has \(O(k)\) terms and admits a direct evaluation in Section~\ref{sec:exact}. A single test guarantees this value against every admissible law.
\end{theorem}

\begin{proof}
\emph{Constructing the test.}
Use the function \(g(t)\) corresponding to a maximizing term in \eqref{eq:cap}, respectively
\[
      0,\qquad \frac{t-r}{1-r},\qquad
      1-\frac{P_{uv}(t)}{B_{uv}} .
\]
Each is at most 1 on the grid, since \(P_{uv}\) is nonnegative there. For every retained pair,
\begin{equation}\label{eq:score}
             g(t_e)+g(t_f)\le0.
\end{equation}
This is immediate for the affine choices. For the quadratic, put \(z=(t_e+t_f)/2\le r\). The pair average of \(P_{uv}\) is at least \(H(z)-(u+v)z+uv\). The latter is nonincreasing up to \(r\), since the slopes of \(H\) there are at most \(u+v\). Its value at \(r\) is \(B_{uv}\).

On display \(o\), take the signed score
\[
 s(o)=\max\big(\{-1\}\cup\{g(t_e):o\in R_{k-e},\ e\text{ used}\}\big),
 \qquad q(o)=(1+s(o))/2,
\]
where the blind test skips the tied input. For truth 1 and error \(e\) this score is at least \(g(t_e)\). For truth 0 and error \(f\) it is at most \(-g(t_f)\) by \eqref{eq:score}. A skipped tie contributes zero in the blind game, at least \(g(0)\) by the retained tie pair. Hence the expected signed success is at least \(\E g(T)\), which is at least the selected term because its quadratic coefficient is nonpositive.

\emph{An attaining distribution.}
For \(m\le r\) apply Lemma~\ref{th:centre} at \(m\). Suppose \(m>r\). The first two terms and \(S\ge H(m)\) give \(0<d\le1\) (use \(\E_{Q_m}P_{uv}\ge0\) for the last bound). Set \(x=r+(m-r)/d\in[m,1]\). The law in \eqref{eq:law} has mean \(m\). If \(x\) is at most the first grid point above \(r\), \(H\) is affine on \([r,x]\), so its second moment is \(H(m)\). Otherwise choose successive \(r<u<v\) bracketing \(x\), allowing equality at the upper endpoint. Its second moment is
\[
 (1-d)H(r)+dH(x)=(u+v)m-uv+(1-d)B_{uv}\le S
\]
by the corresponding term in \eqref{eq:cap}. Route the \(Q_r\) part to identical laws. The remaining mass contributes at most \(d\) in signed success. For a blind replicator, when \(Q_r\) is supported on positive margins, any shared count can be split proportionally since both components there have the same orientation. A tie or a symmetric \(Q_0\) cancels automatically. Thus the bound holds with a single legal kernel. This also shows that revealing the least favourable law to the observer would not improve the guarantee.
\end{proof}

\newpage
\begin{corollary}[Exactly when the panel beats one voter]\label{th:gain}
For \(0<m<1\), strict improvement over \(p=(1+m)/2\) is guaranteed under either an upper bound or an exact second moment precisely when
\begin{equation}\label{eq:gain}
 \boxed{\quad m>r\quad\text{and}\quad
 S<S_*=(1-m)H(r)+mH\big(r+(m-r)/m\big).\quad}
\end{equation}
For \(k\ge2\) and \(m>r\) the equivalent correlation threshold is
\begin{equation}\label{eq:rho}
    \rho_*=\frac{k(S_*-m^2)/(1-m^2)-1}{k-1}.
\end{equation}
The inequality is strict. If \(m\le r\), no feasible correlation guarantees improvement. For a known law, \eqref{eq:scan} still decides that particular panel's performance.
\end{corollary}
\begin{proof}
For \(m>r\) the affine lower bound is at most \(m\). Substitute \(d=m\) into the construction in Theorem~\ref{th:cap}. Its second moment is \(S_*\) and its signed value is at most \(m\). If \(S<S_*\), the bracketing argument of that proof forces a quadratic term strictly above \(m\), since the affine first interval would give \(S_*=H(m)\). For \(m\le r\) start instead with \(Q_m\) at moment \(H(m)\). In both cases interpolate the counterexample with the unanimity law having masses \(p,1-p\) at \(1,-1\). This preserves the mean and reaches any higher exact second moment up to 1. Choose no copying on unanimous inputs in both components, even for the informed player. This choice is free since their displays are disjoint from all nonunanimous displays, and the hidden component has no unanimous inputs for \(k\ge2\). The unanimity law then has output total variation \(m\). For \(k=1\) the value is trivially \(p\). Convexity of total variation gives the desired upper bound. At \(m=0\) symmetric laws attain chance for all feasible moments, and \(m=1\) already gives perfect accuracy.
\end{proof}

\section{Exact correlation and the role of panel size}\label{sec:exact}

\begin{theorem}[Exact moments when \(b+1\) divides \(k\)]\label{th:fixed}
If \(k\) is a multiple of \(b+1\), put \(r=(b-1)/(b+1)\). For either game,
\begin{equation}\label{eq:fixed}
 \mathcal D_G^{=}(m,S)=
 \max\left\{\mathcal D_G^{\le}(m,S),\ m-\frac{r(1-S)}{1-r^2}\right\}.
\end{equation}
\end{theorem}
\begin{proof}
The extra term uses the score \(g(t)=t-r(1-t^2)/(1-r^2)\). It is convex and at most one on \([-1,1]\). By \eqref{eq:compat}, the continuous polygon of compatible margin pairs has vertices \((1,-1),(-1,1),(r,r),(-r,-r)\), degenerating to a segment for \(b=1\). The sum of the two scores is nonpositive at each vertex and hence throughout the polygon. The test in Theorem~\ref{th:cap} proves the lower bound with the exact moment.

For \(m>r\) and \(S<(1+r)m-r\), the law \eqref{eq:law} must spend exactly \(S\). Indeed the affine term would use \(x=1\) and cost \((1+r)m-r\), so a quadratic wins. Its moment constraint is tight since the average of \(P_{uv}\) under \(Q_r\) is \(B_{uv}\) and its average under \(Q_x\) is nonnegative. For \(m\le r\) and \(S\le r^2\), mix \(Q_m\) with a law on \(\{-r,r\}\) of mean \(m\) to reach \(S\). Every margin used is self-compatible and can be sent to a diagonal display.

In the remaining region set \(w=(1-S)/(1-r^2)\) and \(d=[m-rw]_+\). Put mass \(w\) on \(\{-r,r\}\) with signed mean contribution \(m-d\), and the rest on \(\{-1,1\}\) with contribution \(d\). This is feasible because \(w\le1,\ 0\le m-d\le rw,\ d\le1-w\), the last inequality following from \(S\ge(1+r)m-r\). The first part is hidden and the second has signed value \(d\). This gives the matching upper bound, including \(r=0\).
\end{proof}

\newpage
\paragraph{Computing the cap without a scan.}
For \(m>r\) let \(L\) be the line through \((r,H(r))\) and \((m,S)\). By \eqref{eq:law}, minimizing \(d\) is equivalent to taking the largest \(x\in[m,1]\) with \(H(x)\le L(x)\), then setting \(d=(m-r)/(x-r)\). If \(L(1)\ge1\), use \(x=1\). Otherwise round the larger root of \(z^2=L(z)\) down to the grid, obtaining \(u\), and put \(v=u+2/k\). Indeed the first grid point above \(r\) satisfies \(H\le L\) by convexity and linearity on the first interval. At grid points \(H(z)=z^2\), so \(u\) is the last feasible grid point. With \(A=L(u)-u^2\) and \(B=v^2-L(v)>0\), linear interpolation gives \(x=u+(v-u)A/(A+B)\). This takes a constant number of arithmetic operations with square root and floor. For rational inputs an integer square root suffices after clearing denominators. Bit costs depend on input size.

\paragraph{Finite program for any exact moment.}
For unaligned panels the following alternative also covers the blind game. Enumerate the vertices \(w\) of the moment polytope. Each has at most three positive entries, since a larger support permits a nonzero perturbation preserving mass and both moments in both directions. Use variables \(0\le l_x\le q(o)\le h_x\le1\) for each \(o\in R_x\), and maximize \(d\) subject to
\[
  d\le\sum_x(L_x^G(w)l_x-R_x^G(w)h_x)
        \qquad\text{for every vertex }w .
\]
Here the capacities are those of Theorem~\ref{th:scan}. For a fixed test take the true minimum and maximum on each rectangle. The worst signed payoff is concave in \(w\), being an infimum of linear payoffs over kernels, so its minimum is attained at a vertex. The program therefore gives \(\mathcal D_G^=\) without exchanging the order of the players. For an upper bound add the vertices with inactive moment constraint, supported on at most two points.

\subsection{How many votes suffice at zero correlation?}
At \(p=5/6,\ b=2\), both games give the same guarantees in Table~\ref{tab:sizes}. With \(k=12\) the strict condition is \(\rho<1/55\). This number describes a worst-case guarantee. A particular law above the boundary can still perform well.

\begin{center}
\begin{minipage}{.93\linewidth}
\centering
\begin{tabular}{@{}rrrrl@{}}
\toprule
\(k\) & \(S_*\) & \(\rho_*\) & \(\mathcal V_G^{=}(\rho=0)\) & Compared with \(5/6\)\\
\midrule
6  & \(14/27\) & \(-1/25\) & \(19/24\) & Lower\\
9  & \(41/81\) & \(0\) & \(5/6\) & Equal\\
12 & \(1/2\) & \(1/55\) & \(31/36\) & Higher\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:sizes}\par\smallskip
{\small\textbf{Table \thetable.} Sharp guarantees under pairwise independence.}
\end{minipage}
\end{center}
\begin{center}
\begin{tikzpicture}[x=10.35cm,y=13cm,font=\small]
\foreach \y/\lab in {.75/{3/4},.83333333/{5/6},1/{1}}{
 \draw[black!14] (-.090909,\y) -- (1,\y);
 \node[left=3pt] at (-.090909,\y) {\(\lab\)};
}
\draw[black!60] (-.090909,.694)--(-.090909,1.008);
\draw[black!60] (-.090909,.694)--(1,.694);
\foreach \x/\lab in {-.090909/{-1/11},.0181818/{1/55},.1272727/{7/55},.5/{1/2},1/{1}}{
 \draw[black!60] (\x,.694)--(\x,.689);
 \node[below=1pt] at (\x,.689) {\(\lab\)};
}
\draw[rust,thick,densely dashed] (-.090909,.8333333)--(1,.8333333);
\draw[black!40,densely dotted] (.0181818,.694)--(.0181818,.8333333);
\draw[black!40,densely dotted] (.1272727,.694)--(.1272727,.75);
\draw[ink,very thick] (-.090909,1)--(.0181818,.83333333)--(.1272727,.75)--(1,.75);
\draw[teal,very thick] (.1272727,.75)--(1,.83333333);
\fill[ink] (.0181818,.83333333) circle (1.85pt);
\fill[ink] (.1272727,.75) circle (1.85pt);
\fill[ink] (0,.8611111) circle (1.85pt);
\draw[ink,thin] (0,.8611111)--(.078,.91)--(.115,.91);
\node[right,ink] at (.115,.91) {\(\rho=0,\quad V=31/36\)};
\node[above,rust] at (.73,.834) {one voter};
\node[above,teal,rotate=6.8] at (.51,.787) {exact correlation};
\node[below,ink] at (.63,.748) {correlation cap};
\node[anchor=west] at (1.035,.689) {\(\rho\)};
\node[anchor=west,ink] at (.09,.981) {\textbf{Guaranteed accuracy}\quad \(k=12,\ b=2,\ p=5/6\)};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{.93\linewidth}\small
\refstepcounter{figure}\label{fig:exact}
\textbf{Figure \thefigure.} Both guarantees coincide up to \(7/55\). Above that point an exact correlation rules out the previous worst law, whereas a cap still permits it. At correlation one, all voters agree and the exact-moment value returns to \(5/6\).
\end{minipage}
\end{center}

\newpage
\paragraph{Which assumptions matter?}
Apart from \((k,b)=(4,2)\), both correlation-cap games coincide. In fact the informed score and the exchangeable upper witness give the same cap formula even if one allows arbitrary conditional vector laws subject only to the overall mean and second moment of \(T\). The score inequality holds pointwise for each truth. For the blind game this enlargement also removes the exceptional case. At \(k=4,b=2\), choose tied one-sets uniformly from \(\{12,34\}\) under truth 1 and from \(\{13,24\}\) under truth 0, where \(12\) denotes \(\{1,2\}\). The original order now reveals the truth on ties, preserving each voter's marginal. In the informed upper witness the remaining counts used with the pair \((1,2)\) have positive margins, so the blind player can implement its routing. For means below \(r_\I\) the construction uses only that pair and surplus ties. This extension constrains the aggregate moment, without requiring identical pairwise laws.

\section{Limits for a fixed replication cap}\label{sec:fixedlimits}
Put \(a=(b-1)/(b+1)\), and let \(k\) grow with \(b\) fixed. At \(m>a\) the limiting threshold from Corollary~\ref{th:gain} is
\begin{equation}\label{eq:limit}
                   \rho_\infty=\frac{(m-a)^2}{m(1+m)} .
\end{equation}
In fact \(r_G=a+O(k^{-1})\) and \(0\le H(t)-t^2\le k^{-2}\). Substitution into \eqref{eq:gain} gives \(S_*=m^2+(1-m)(m-a)^2/m+O(k^{-1})\). For \(p=5/6,\ b=2\) the limit is \(1/10\). The finite thresholds in Table~\ref{tab:sizes} can be much smaller.

\begin{theorem}[Fixed cap and the transition at critical accuracy]\label{th:window}
For a constant correlation cap \(\rho\in[0,1]\) and \(0\le m<1\), put \(v=(1-m^2)\rho\). If \(m>a\), then
\[
 \lim_{k\to\infty}\mathcal D_G^{\le}=
 \max\left\{\frac{m-a}{1-a},\,\frac{(m-a)^2}{(m-a)^2+v}\right\}.
\]
For \(m\le a\) the limit is zero. More precisely, for \(m_k=a+\gamma/\sqrt{k}+o(k^{-1/2})\) and zero correlation cap,
\[
 \lim_{k\to\infty}\mathcal D_G^{\le}=
       \frac{[\gamma]_+^2}{1-a^2+[\gamma]_+^2}.
\]
\end{theorem}
\begin{proof}
For \(m>r_G=r\) let \(d_0=(m-r)/(1-r)\). By the proof of Theorem~\ref{th:cap}, the value is the smallest \(d\in[d_0,1]\) for which
\[
 F(d)=(1-d)H(r)+dH\big(r+(m-r)/d\big)\le S.
\]
The function is nonincreasing by convexity of \(H\). Replacing \(H(t)\) by \(t^2\) gives \(m^2+(m-r)^2(1/d-1)\) with error between zero and \(k^{-2}\), uniformly in \(d\). For fixed \(m>a\) the two resulting bounds on the smallest \(d\) converge to the stated maximum, also for \(v=0\). For the transition, \(d_0\to0\) on indices with \(m_k>r\). Multiply the moment comparison by \(k\). Then \(k(S-m_k^2)\to1-a^2\), \(k(m_k-r)^2\to\gamma^2\) on those indices, and the interpolation error vanishes. For \(\gamma=0\) every fixed positive \(d\) eventually works. Indices with \(m_k\le r\) give zero directly. This proves the zero-cap result at \(m=a\), which also implies the result for larger caps by monotonicity. For \(m<a\) eventual collapse is immediate.
\end{proof}

\newpage
\section{Growing caps and rare errors}\label{sec:rare}
Let \(k,b\to\infty\), \(k/b\to\lambda\in(0,\infty)\). The accuracy \(p=b/(b+1)\) makes the expected displayed margin \(\E[k-(b+1)E]\) vanish when an informed replicator shows every correct vote once and every error \(b\) times. We compare two different independence assumptions at this same marginal accuracy.

\subsection{A known limiting count law}
\begin{theorem}[Tight error counts]\label{th:pois}
Suppose exchangeable errors have known count laws with \(E\Rightarrow Z\), where \(Z\) is nonnegative and integer valued. Write \(T_s=\PP(Z\ge s)\), \(\pi_s=\PP(Z=s)\). For both games \(V_G\to1-F/2\), with \(F\) as follows.
\begin{itemize}
\item For nonintegral \(\lambda\), \(F=T_{\ceil{\lambda}}\).
\item For \(\lambda=h\) a positive integer, set \(j=k-hb\). If \(j\le h\) eventually, \(F=T_h\). If \(j>h\) is eventually fixed, \(F=T_{h+1}+\min(\pi_h,T_j)\). If \(j\to+\infty\), \(F=T_{h+1}\).
\end{itemize}
For oscillating residuals these statements apply along subsequences. In particular, independent errors at the critical accuracy give \(Z\sim\Pois(\lambda)\).
\end{theorem}
\begin{proof}
Tightness makes the error of original majority tend to zero, hence Lemma~\ref{th:gap} lets us use the informed matching. Remove all counts above a fixed \(K\) on both sides. The change in matched mass is at most \(2\PP(E>K)\), small in the iterated limit. On this finite graph the last two inequalities of \eqref{eq:compat} are eventually automatic.

For nonintegral \(\lambda\), precisely the counts at least \(\ceil{\lambda}\) form a complete bipartite block. For integer \(h\) the counts below \(h\) are isolated and those above \(h\) form a complete block. Count \(h\) meets itself exactly when \(j\le h\). It meets a block count \(f\) exactly when \(f\ge j\) for large \(k,b\), since \(j=o(b)\). For \(j>h\), let \(C\) be the block mass, \(A\) the mass at \(h\), and \(B\) the eligible mass in the block. The maximum is \(C+\min(A,B)\). Send \(\min(A,B)\) from \(h\) in each direction and match the equal remaining block masses. Conversely, the left block contributes at most \(C\), and \(h\) contributes at most \(\min(A,B)\). Pass to limiting probabilities and let \(K\) grow. The binomial-to-Poisson limit follows from \(k/(b+1)\to\lambda\).
\end{proof}

\subsection{A different limit under pairwise independence}
\begin{theorem}[Critical accuracy with pairwise independent votes]\label{th:pair}
Let \(k\ge2,\ b\ge1,\ p=b/(b+1)\), \(\nu=k/(b+1)\), and let \(S_0\) be the second moment in \eqref{eq:moments} at \(\rho=0\). For each game put \(c=c_G\) from \eqref{eq:centre}. Then
\begin{equation}\label{eq:sandwich}
 1-\frac{\nu}{c}=\mathcal D_G^{\le}(m,S_0)
     \ \le\ \mathcal D_G^=(m,S_0)
     \ \le\ 1-\frac{\nu}{c}+\frac1k .
\end{equation}
Consequently the worst accuracy with exact pairwise independence converges to \(1-\lambda/(2C)\). Here \(C=\ceil{\lambda}\) for nonintegral \(\lambda\). For \(\lambda=h\in\mathbb Z_{>0}\), use the following residual rule along subsequences.
\[
 C=\begin{cases}
           h & k-hb\le h,\\
           h+1/2 & k-hb=h+1,\\
           h+1 & k-hb\ge h+2 .
    \end{cases}
\]
\end{theorem}
\newpage
\begin{proof}
We have \(c\ge\nu\). Put weight \(\nu/c\) on the nearest-integer randomization of the error count at mean \(c\) and all remaining weight on zero errors. This is the boundary law from Lemma~\ref{th:centre} mixed with a perfect panel. The variance of \(E\) is
\[
           \nu\left(c-\nu+\frac{\delta}{c}\right),\qquad
           \delta=\begin{cases}0&c\text{ integral},\\1/4&c\text{ half-integral but nonintegral}.\end{cases}
\]
This is at most \(\nu(1-1/(b+1))=kp(1-p)\). For integral \(c\) the claim follows from \eqref{eq:centre}, including \(k=4,b=2\). For half-integral \(c\) we have \(c-\nu=1/2-1/(b+1)\) and \(1/(4c)\le1/2\). The affine bound in \eqref{eq:cap} is \(1-\nu/c\), proving equality for the cap.

Mix this law with unanimity at the same mean. The latter has error-count variance \(k^2p(1-p)\), so a weight of at most \(1/k\) reaches the target \(kp(1-p)\) exactly. Exchangeability then gives pairwise independence. Keep a common choice of no copying on unanimous inputs throughout. Convexity of total variation bounds the increase in signed value by that weight. This proves \eqref{eq:sandwich}. For nonintegral \(\lambda\), the remainder of \(k\) modulo \(b+1\) eventually exceeds 1 with quotient \(\floor{\lambda}\). For integral \(h\), write \(k=h(b+1)+(j-h)\) with \(j-h=o(b)\) and apply \eqref{eq:centre} on each side of zero.
\end{proof}

\paragraph{An explicit family approaching chance.}
Take \(k=h(b+1)\) for any fixed positive integer \(h\). Theorem~\ref{th:fixed} gives
\[
       \mathcal V_G^{=}(m,S_0)=\tfrac12+\frac{m}{2k},\qquad
       m=\frac{b-1}{b+1}.
\]
An attaining law puts probability \(1-1/k\) at \(E=h\), \(p/k\) at \(E=0\), and \((1-p)/k\) at \(E=k\). It has exactly the binomial mean and variance. At \(E=h\), displaying the minority \(b\) times and the majority once yields \((bh,bh)\). Only unanimous inputs distinguish the truths. The optimal accuracy tends to \(1/2\) as \(p\to1\), even for an observer who knows this law. The rare all-wrong outcome carries a nonvanishing part of the second moment of the error count.

\paragraph{The hundred-voter example.}
Take \(h=1,\ k=100,\ b=99\). The three probabilities at \(E=0,1,100\) are \(0.0099,0.99,0.0001\). On 99 percent of trials exactly one voter errs and a \(99\)-to-\(99\) display hides the answer. The other trials contribute \(0.0099\) correct decisions, giving \(0.495+0.0099=0.5049\). Under joint independence every pair of nonunanimous counts is compatible, so both games give \((1+0.99^{100}-0.01^{100})/2\approx0.683016\).

\begin{center}
\begin{minipage}{.99\linewidth}
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Sequence & Joint independence & Worst pairwise independence\\
\midrule
\(b=k\) & \(1/2+1/(2\mathrm e)\approx0.6839\) & \(1/2\)\\
\(b=k-2\) & \(2/\mathrm e\approx0.7358\) & \(2/3\)\\
\(b=k-\floor{\sqrt{k}}\) & \(1/2+1/\mathrm e\approx0.8679\) & \(3/4\)\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:limits}\par\smallskip
\begin{minipage}{.95\linewidth}\small
\textbf{Table \thetable.} Limiting accuracies at \(k/b\to1\). All three independent count laws tend to \(\Pois(1)\). The first and last independent limits differ by \(1/(2\mathrm e)\), about 18.39 percentage points. The pairwise column minimizes over laws at each finite size.
\end{minipage}
\end{minipage}
\end{center}

\newpage
\section{Relation to earlier work and scope}\label{sec:scope}
The earlier version \cite{original} treats the conditionally independent case, including \eqref{eq:prefix}, the four-voter example, the information bound and the Poisson staircase. Bara \cite{bara} studies inference when evidence ancestry is hidden. Optimal transport for adversarial binary classification appears in Pydi and Jog \cite{pydi}, and convex bipartite matching has a classical greedy theory \cite{glover}. Here the truth-blind kernel requires cancellation on ordered inputs before matching. The two monotone endpoints allow a weighted scan even when the likelihood difference changes sign repeatedly.

Kaniovski \cite{kaniovski} discusses why pairwise information need not determine majority accuracy. Zaigraev and Kaniovski \cite{jury} bound the competence of homogeneous juries using moments. De Oliveira, Ishii and Lin \cite{oliveira} study robust aggregation with unknown dependence across information sources. Nishiyama \cite{nishiyama} gives a sharp real-line total-variation bound with specified means and variances. Our question combines an optimized randomized observer, a discrete margin grid and bounded anonymous copying. The finite threshold uses the two interpolated moments in \eqref{eq:gain}. A correlation above it permits failure of the guarantee but does not diagnose a particular panel.

The model assumes a known original panel size, equal prior probabilities, binary decisions and variable output size. The comparison voter is sampled from the original panel before replication. The results make no empirical assumption that language-model errors follow any of the displayed laws. Fixed output budgets, authenticated sources and estimated moments with sampling uncertainty require separate analysis.

\paragraph{Reproducibility and attribution.}
Scripts in a separate research archive reproduce 1,200 original exact cut checks and 480 numerical programs. Additional checks include 800 asymmetric integer cuts, 1,200 prefix comparisons, 9,494 rational cap certificates, 2,242 rational exact-moment certificates for aligned panels, 812 critical-regime checks and 1,956 direct numerical observer programs. The last group compares 1,292 values and 664 strict-gain decisions. That archive records the grids and tolerances.

Viktor Diakin directed the research and selected the question of dependence and the loss of collective advantage. The earlier preprint records its AI tools \cite{original}. OpenAI ChatGPT (Codex, based on GPT-6) developed the extensions, wrote and executed the additional checks and drafted this revision. The numerical comparisons are internal checks. No claim of priority is made.

\end{document}